\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=25mm,bottom=26mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathpazo,booktabs,xcolor,fancyhdr,microtype}
\usepackage{hyperref}
\definecolor{ink}{HTML}{173856}
\definecolor{accent}{HTML}{006953}
\hypersetup{colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent,
 pdfauthor={Vamshi Jandhyala},pdftitle={The Sperner property of ordered set partitions}}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}

\begin{document}

{\LARGE\bfseries\color{ink} The Sperner property of ordered set partitions\par}
\smallskip
{\color{accent}\textbf{\href{https://orcid.org/0009-0006-6708-5805}{Vamshi Jandhyala}}}\quad Independent researcher, London\par
{\small \href{https://doi.org/10.5281/zenodo.25251798}{doi:10.5281/zenodo.25251798}\quad Preprint, not peer reviewed\quad CC BY 4.0}

\sect{1. The result and the two ranges}

Fix an integer $n\ge1$. Let $L_b$ consist of the ordered partitions of $[n]$ into $b$ nonempty blocks. A cover merges two consecutive blocks. Write $W_b=|L_b|=b!\,S(n,b)$.

\textbf{Theorem.} For every $n\ge1$, each pair of consecutive levels admits a matching saturating the smaller level. In particular the width of the ordered partition poset is
\[
                         \max_{1\le b\le n} b!\,S(n,b).
\]

To see the implication, the level sizes are unimodal. Indeed, with $P_n(x)=\sum_b W_bx^b$ the insertion recurrence gives $P_{n+1}=x((1+x)P_n)'$. Starting with $P_1=x$, Rolle's theorem puts all zeros in $[-1,0]$, and Newton's inequalities give log concavity. Choose matchings toward a largest level, breaking ties toward it. Their union partitions the poset into chains, each meeting that level once. This proves the width assertion, including the one-level case. Adjoining a bottom element to obtain the face lattice of the permutohedron also preserves the width.

Fix two levels. Call $L_{n-h}$ the coarse level and $L_{n-h+1}$ the fine level, with $1\le h<n$. Put $m=n-1$. We will show
\begin{align*}
 n\le 2+\tfrac{104}{29}(h-1)&\quad\Longrightarrow\quad
  \text{a matching saturating the coarse level},\\
 n>2+\tfrac{104}{29}(h-1),\quad h\ge3&\quad\Longrightarrow\quad
  \text{a coupling of the two uniform laws on covers}.
\end{align*}
Such a coupling implies the desired matching by Hall's theorem. A subset of one level has at least its own fraction of the other level as neighbours. We treat $h=1,2$ separately.

\textbf{Idea.} A composition of $n$ records just the block sizes. After a reduction to compositions, start with equal mass on the $h$ possible refinements of each coarse composition. Correct the mass using a function of the fine composition. To prove positivity, we vary the rates continuously from constant rates to the desired ones. At a hypothetical first zero we bound the largest corrected mass and use it to rule out the zero. The crucial cancellation is an identity on the subsets of a single $(h+1)$-set.

\textbf{Context.} Rossi posed the question in \cite{mo}. Rossi \cite{rossi} established adjacent matchings outside a window around the peak. The normalized matching construction in \cite{iis} covers $3(n-1)\ge(10+\sqrt{35})(h-1)$. We use its omitted cuts, influence estimate and additive correction idea. The new bound tracks how a merge alters the rates at both neighbouring cuts, and how those merges in turn affect the original cut. Sections 3--6 give a different equation for the potential and a direct bound on its corrected edge weights. Section 7 describes the Lean proof of the antichain bound.

\newpage
\sect{2. A weighted degree comparison}

Suppose $n\le 2+104(h-1)/29$. Give a split into ordered blocks of sizes $a,b$ weight $H(a)+H(b)$, where $H(1)=29$, $H(2)=12$, $H(3)=2$ and $H(s)=0$ for $s\ge4$. The total weight from splitting a particular block of size $s$ is
\[
 B(s)=2\sum_{d=1}^{s-1}\binom{s}{d}H(d).
\]
We will use two elementary estimates.
\begin{equation}
 B(s)-2H(s)\ge150(s-1)-58,\qquad
 B(a+b)-B(a)-B(b)\ge116. \tag{1}
\end{equation}
For the first estimate, equality holds for $1\le s\le4$. Indeed $B(1),\ldots,B(4)$ are $0,116,246,392$. For $s\ge4$ Pascal's identity gives
\[
 B(s+1)-B(s)=58+24s+4\binom{s}{2}\ge150 .
\]
In particular the increments are nondecreasing, starting with $116,130,146$. Thus $B(a+b)-B(b)$ is smallest at $b=1$ for fixed $a$. Subtracting $B(a)$ gives at least $116$.

If the finer endpoint has block sizes $s_1,\ldots,s_{n-h+1}$, its weighted degree is at most $2\sum_i H(s_i)$. The coarser endpoint has degree at least $\sum_i B(s_i)+116$ by (1). Thus the latter degree exceeds or equals the former, since
\[
 150(h-1)-58(n-h+1)+116=208(h-1)-58(n-2)\ge0 .
\]
Every coarse vertex has positive degree, since a nonsingleton block can split off a singleton. Divide each edge weight by its coarse degree. Each coarse vertex sends one unit, each fine vertex receives at most one, and Hall's theorem applies.

\textbf{The two smallest values of $h$.} If $h=1$, the degrees on the coarse and fine levels are respectively $2$ and $n-1$, so ordinary degree comparison suffices in either direction. If $h=2$ and $n\le6$, every coarse degree is at least $4$ and each fine degree is $n-2\le4$. For $h=2$ and $n\ge7$ assign a split into sizes $a,b$ the weight $1/\binom{a+b}{a}$. Each coarse vertex has weighted degree $2$, since a block of size $s$ contributes $s-1$. On the fine side just one block has size two, the others size one, so the degree is at least $(n-2)/2-1/3>2$. Normalize from the fine side in this case.

\sect{3. Compositions and incidence weights}

Henceforth $h\ge3$ and $n>2+104(h-1)/29$. Define a shape by omitting the cuts $S\subseteq[m]$ in a line of $n$ places. Thus $\{2,3\}$ for $n=5$ gives sizes $(1,3,1)$. Set $w(S)=\prod_s 1/s!$, with one factor for each block of size $s$. There are $n!w(S)$ ordered partitions of this shape. Coarse shapes $T$ have size $h$ and fine shapes $U$ have size $h-1$. Incidence means $U=T-u$ for $u\in T$, where $+$ and $-$ on sets denote insertion and deletion of one element.

\newpage
For $j\notin S$ put $r_S(j)=w(S+j)/w(S)=r(a,b)$ where
$r(a,b)=1/\binom{a+b}{a}$ and $a,b$ are the block sizes at that cut. Put $r_S(j)=0$ on $S$. Introduce rates
\[
 p_S(j)=(1-t)/2+t r_S(j)\quad(j\notin S),\qquad
 p_S(j)=0\quad(j\in S),\qquad R_S=\sum_j p_S(j),
\]
where $0\le t\le1$. Inserting an element into $S$ can only decrease these rates. We seek a real function $f$ on the fine shapes and a scalar $C$ with
\begin{align}
 g_T(u)&=1+h f(T-u)-\sum_{v\in T} f(T-v), \qquad u\in T,\tag{2}\\
 \sum_{j\notin U} p_U(j)g_{U+j}(j)&=C \qquad\text{for every fine shape } U. \tag{3}
\end{align}
The row sums $\sum_{u\in T}g_T(u)=h$ are automatic. At $t=1$, if $g$ is nonnegative, send mass $w(T)g_T(u)$ from $T$ to $U=T-u$. Equation (3) gives column sums $Cw(U)$, so normalization gives the correct shape marginals. Distribute each mass equally over the labelled covers of the specified shapes. The symmetric group on $[n]$ acts transitively on each shape, so both labelled marginals are uniform.

\textbf{Existence and continuity.} Fix $f$ at one fine shape to be zero. The square linear system (3) in the remaining values and $C$ is nonsingular. In its homogeneous version, remove the $1$ in (2). At a maximum of $f$ the left side of (3) is nonnegative, at a minimum nonpositive, so $C=0$. All neighbours of a maximum under one exchange must be maxima because the rates off $U$ are positive. The exchange graph is connected, so $f=0$. Thus the solution varies continuously with $t$. For the original equations, evaluation at a maximum gives $C\ge\min_U R_U$. At $t=0$ the solution has $f=0$ and $g=1$.

\sect{4. An identity and a positivity criterion}

Fix $T$ and write $U=T-u$. The rates lost on inserting $u$ give
\[
 E_u=\sum_{j\notin U}(p_U(j)-p_T(j))g_{U+j}(j)
     =p_U(u)g_T(u)+D_u .
\]
Only the two outer cuts beside the newly merged block can contribute to $D_u$. The analogous quantities $E_v,D_v$ for $v\in T$ always use this same row $T$. We claim
\begin{equation}
 \big[hR_T+(h+1)p_U(u)\big]g_T(u)
 =\sum_{j\notin T}p_T(j)\sum_{i\in U}g_{T-i+j}(u)
   +C+\sum_{v\in T}E_v-(h+1)D_u . \tag{4}
\end{equation}

\textbf{Proof of (4).} For $j\notin T$, direct expansion of (2) gives
\begin{equation}
 h g_{U+j}(j)-\sum_{v\in T}g_{T-v+j}(j)
 = h g_T(u)-\sum_{i\in U}g_{T-i+j}(u)-g_{U+j}(j). \tag{5}
\end{equation}
Put $P_{xy}=f((T+j)-x-y)$ for distinct $x,y$ in $T+j$, and $B_x=\sum_{y\ne x}P_{xy}$. Both sides of (5) are $h^2P_{uj}-hB_u-hB_j+\sum_{v\in T} B_v$ by symmetry of $P$. Here $T+j$ has $h+1$ elements, so each $B_x$ contains $h$ terms. Multiply (5) by $p_T(j)$ and sum over $j\notin T$. By (3) the left side sums to $\sum_v E_v-hE_u$ and the last term on the right sums to $-C+E_u$. Rearranging gives (4).

\newpage
\textbf{Two local bounds.} Write $\rho=r_U(u)=r(a,b)$, where $a,b$ are the sizes joined at $u$. We need bounds in both directions. First, inserting $u$ reduces the sum of the $r$'s by at most $5/6$ \cite{iis}. For an outer block of size $d$ adjoining $a$ the loss at that cut is
\[
 \Delta(a,b;d)=r(a,d)-r(a+b,d)\le
 \frac{1}{a+1}-\frac{1}{a+b+1}.
\]
Indeed $r(a,d)-r(a+1,d)=d\,r(a,d)/(a+d+1)$ decreases weakly with $d\ge1$, since the ratio at successive $d$ is $(d+1)^2/[d(a+d+2)]\le1$. Sum over $a$ through $a+b-1$. The right outer cut has the analogous bound with $a,b$ exchanged. Suppose $a\le b$. If $a\ge2$, the total outer loss is at most $1/(a+1)\le1/3$ since $1/(b+1)\le2/(a+b+1)$. If $a=1$, adding the loss at $u$ gives $1/2+2/((b+1)(b+2))\le5/6$. This proves the bound in both cases.

Second, let $\rho_j=r_{U+j}(u)$ for $j\notin T$. Then
\begin{equation}
 \sum_{j\notin T} r_T(j)(\rho-\rho_j)\le \tfrac29\rho . \tag{6}
\end{equation}
Only the two outer cuts matter. For the one adjoining $a$ put $A=a+b$ and let $d$ be the outer size. Then
\[
 1-\frac{\rho_j}{\rho}=1-\prod_{\ell=1}^d\frac{a+\ell}{A+\ell}
 \le\frac{db}{A+1},\qquad
 r_T(j)=\binom{A+d}{d}^{-1}\le\frac{1}{d(A+1)} .
\]
For the last inequality, $\binom{A+d}{d}/(A+1)$ increases with $A\ge2$ and at $A=2$ equals $(d+1)(d+2)/6\ge d$ for integral $d\ge1$. Adding both sides gives $A/(A+1)^2\le2/9$ after division by $\rho$.

\sect{5. Positivity by a maximum argument}

Let $n_0=\lfloor104(h-1)/29\rfloor+3$ be the least $n$ in this range. Set
\[
 L=\frac{n_0-1}{2h}-\frac56,\quad c_0=L+\frac{5}{6h},\quad
 z=1+\frac1h,\quad s=\frac{z}{1+2(h-1)/(9hL)} .
\]
For $h\ge25$ we may instead fix $L=9/10$, $c_0=47/50$, $s=4/5$. These lower choices satisfy $s(1+2(h-1)/(9hL))\le z$. In all cases $L\ge2/3$ (check $h=3,4$ directly, then use $n_0>104(h-1)/29+2$). By the first local bound, starting at the empty set gives $\sum_j r_S(j)\ge m/2-5|S|/6$. In particular $c=C/h\ge c_0$, since $p_S(j)\ge r_S(j)$.

\textbf{Criterion.} Suppose that for every $T,u$,
\begin{equation}
 \sum_{j\notin T}\frac{r_U(j)-r_T(j)}{L+s r_U(j)}\le q,
 \qquad q\big[1+z(1+1/(2c_0))\big]<1. \tag{7}
\end{equation}
Then $g$ is positive throughout the interpolation.

\newpage
\textbf{Proof of the criterion.} Suppose there is a first zero, at some $t>0$. By continuity all edge weights are then nonnegative. Set $\delta=(1-t)/2$ and
\[
                  M=\max_{T,u}\big(L+s r_{T-u}(u)\big)g_T(u).
\]
Equation (7) gives $0\le D_u\le tqM$ at every edge. Since $p_{T-v}(v)\le1/2$ and the row sum is $h$,
\begin{equation}
                 0\le\sum_{v\in T} E_v\le h/2+htqM . \tag{8}
\end{equation}

Choose an edge attaining $M$, and write $G=g_T(u)$ and $\rho=r_U(u)$. In the double sum of (4), $r_{U-i+j}(u)\ge r_{U+j}(u)=\rho_j$ because restoring cut $i$ can only increase rates at other cuts. Thus
\[
 g_{T-i+j}(u)\le\frac{L+s\rho}{L+s\rho_j}G
 \le\left(1+\frac{s}{L}(\rho-\rho_j)\right)G .
\]
Using (6) and $\sum_{j\notin T}(\rho-\rho_j)\le2\rho$, the double sum is at most
\[
        (h-1)\left[R_T+\frac{s\rho}{L}\left(\frac{2t}9+2\delta\right)\right]G .
\]
Subtract this upper bound from the left side of (4). Since $R_T\ge thL+(m-h)\delta$ and $p_U(u)=t\rho+\delta$, the resulting expression is at least
\[
 \left\{th\left[L+\left(z-\frac{2(h-1)s}{9hL}\right)\rho\right]
       +\delta\left[m+1-\frac{2(h-1)s\rho}{L}\right]\right\}G
 \ \ge\ thM .
\]
Indeed the coefficient of $\rho$ in the first bracket is at least $s$ by design. The second bracket is nonnegative since $s\le4/3$, $\rho\le1/2$, $L\ge2/3$ and $m+1\ge 3h$.

From (4) and (8), dropping the nonpositive term $-(h+1)D_u$, we obtain
\[
              tM\le c+1/2+tqM,\qquad
              tM\le\frac{c+1/2}{1-q}.
\]
Now apply (4) at an edge with $g_T(u)=0$. Its double sum and all $E_v$ are nonnegative. Hence
\[
       c\le ztqM\le \frac{zq(c+1/2)}{1-q},
\]
contrary to (7) and $c\ge c_0$. This proves the criterion.

\sect{6. Checking the criterion}

Only outer cuts enter (7). The contribution on the side of $a$ is
\[
             F(a,b;d)=\frac{\Delta(a,b;d)}{L+s r(a,d)} .
\]
A missing neighbour contributes zero. We bound the two sides separately, so their outer block sizes need not be compatible with each other.

\newpage
\textbf{The infinite range.} For $h\ge25$ the formulas allow $L\ge 9/10$, $c_0\ge47/50$, $s\ge4/5$ and $z\le26/25$. Indeed $L>52/29-5/6-(52/29-1/2)/h$, and the analogous bound for $c_0$ follows by adding $5/(6h)$. In particular $L\ge s/2$. We show that $q=1/(2L+s)$ suffices.

Assume $a\le b$. If $a\ge2$, or $a=1$ and $b\le2$, the total outer loss is at most $1/3$ by the first local bound and its calculation. Since $r(a,d)\ge\Delta(a,b;d)$, concavity and monotonicity of $x/(L+sx)$ bound the sum of contributions by
\[
             2\frac{1/6}{L+s/6}=\frac{2}{6L+s}\le\frac{1}{2L+s}.
\]
It remains to consider $a=1$, $b\ge3$. The contribution on the $b$ side is at most $1/[L(b+1)(b+2)]$. If the outer size on the $a$ side is one, the contribution there is $(1/2-1/(b+2))/(L+s/2)$. The sum is at most $1/(2L+s)$ since $(b+1)L\ge L+s/2$. Otherwise $r(1,d)\le1/3$ or the neighbour is absent. The two contributions sum to at most
\[
       \frac{1}{3L+s}+\frac{1}{20L}\le\frac{1}{2L+s},
\]
because $(2L+s)(3L+s)\le20L^2$. Finally
\[
 1+z(1+1/(2c_0))\le 1+\tfrac{26}{25}(1+\tfrac{25}{47})
 <\tfrac{13}{5}\le 2L+s.
\]
This verifies (7).

\textbf{The finite range.} For $3\le h\le24$, a coarse block has size at most $h+1$. The following finite calculation uses only rational numbers. For each side we maximize over all possible outer sizes, even allowing choices that cannot occur simultaneously. The largest value of the test in (7) is $83/84$, at $h=4$. The accompanying script \texttt{check\_sperner.py} implements these instructions.
\begin{verbatim}
for h = 3,...,24:
    compute n0, L, c0, z, s as in Section 5
    for a,b >= 1 with a+b <= h+1:
        P[a,b] = max(F(a,b;d) for d = 1,...,h+1)
    q = max(P[a,b] + P[b,a] for the same pairs a,b)
    check q * (1 + z * (1 + 1/(2*c0))) < 1
\end{verbatim}
Thus (7) holds in all required cases. Taking $t=1$ proves the coupling, and the two matching arguments complete the proof. \hfill$\square$

\newpage
\sect{7. The Lean verification}

The accompanying archive proves the following statement in Lean 4.34.0 with Mathlib 4.34.0. For every $n\ge1$ and every finite antichain $\mathcal A$ of ordered partitions of $[n]$, there exists $1\le k\le n$ with
\[
                 |\mathcal A|\le k!\,S(n,k).
\]
A largest level attains this bound. Two partitions on the same level are comparable only if equal, since a monotone surjection between identical finite chains is the identity.

\textbf{Encoding.} An ordered partition with $k$ blocks is a surjection from $n$ labels to the ordered set of $k$ block indices. The fibres are its blocks. Refinement means that postcomposition by a monotone surjection produces the coarser labelling. The theorem \texttt{OMA.S\_mo\_515645.main} in \texttt{Sperner.lean} uses this definition and has no assumptions on the existence of flows. In \texttt{Width.lean}, \texttt{width} proves attainment and \texttt{matching} gives an injection along covers between consecutive levels in one of the two directions.

\textbf{Proof structure.} The file \texttt{Transport.lean} adapts the public problem statement and reduction \cite{oma}. It takes two assertions about transport between lists of block sizes as inputs. Each applies when its source level is no larger than its target. This part proves the Hall implications, the level counts and unimodality, and moves an antichain to a largest level. The proof of unimodality uses the Stirling recurrence directly.

The remaining modules prove the transport assertions. In particular \texttt{Central.lean} proves positivity, \texttt{Plan.lean} combines all ranges, and \texttt{Push.lean} transfers the cut weights to lists of block sizes. For the smallest values of $h$, the check uses equal mass on the $h$ refinements of a coarse shape. The fine degree is $\sum_j r_U(j)$, bounded above by $(m-h+1)/2$ and below by $m/2-5(h-1)/6$. These bounds suffice on the two sides of the switch in Section 2.

\textbf{Reproduction.} Run \texttt{sh lean/verify.sh} from the archive root. For $3\le h\le24$ the kernel checks upper bounds obtained by rounding each side up to the next multiple of $10^{-5}$. The separate rational calculation in Section 6 is a cross-check. The final theorem depends only on propositional extensionality, classical choice and quotient soundness.

{\small

\textbf{Use of AI.} The author directed the research and takes responsibility for the paper. Earlier project notes supplied the composition reduction and a weighted split argument. OpenAI Codex (GPT-6) developed the proof for the remaining range, including the positivity estimate, reviewed related work, drafted the manuscript and wrote the verification code. The Lean proof adapts the public open-math-agents statement and reduction credited in Section 7.}
\end{document}